\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.92in]{geometry}
\usepackage{amsmath,booktabs,tikz,hyperref}
\definecolor{navy}{HTML}{173D50}
\definecolor{jade}{HTML}{59B9A5}
\definecolor{coral}{HTML}{E87251}
\definecolor{gold}{HTML}{FFB666}
\definecolor{cream}{HTML}{FFE3B6}
\definecolor{deep}{HTML}{006E66}
\hypersetup{colorlinks=true,urlcolor=deep,linkcolor=deep,citecolor=deep}
\newcommand{\topic}[1]{\par\medskip{\large\bfseries\color{deep}#1}\par\nobreak}
\newcommand{\heading}[1]{\begin{center}{\LARGE\bfseries\color{navy}#1\par}\vspace{5pt}Jadyn Sopha \quad $\cdot$ \quad 12 December 2026\end{center}}
\newcommand{\credit}{\textbf{Provenance.} Jadyn Sopha requested an investigation of an overlooked open problem and is the submitting contact. OpenAI's ChatGPT selected this problem, developed the mathematical argument, wrote and executed the searches, and drafted this text and its figures. Both programs were produced in the same investigation. The results await independent review.}
\newcommand{\reference}{\textbf{Source.} Erich Friedman, \emph{Math Magic}, August 2011, question 2, square-tray table. \url{https://erich-friedman.github.io/mathmagic/0811.html} (accessed 12 December 2026).}
\begin{document}
\heading{Minimum square polyomino puzzles\\ with odd solution counts through 101}
\begin{abstract}
For each odd integer $T$ from 1 through 101, a finite search determines the least side of a square admitting a polyomino puzzle with exactly $T$ tilings and the least number of pieces at that side. In particular the optimal pairs are $(9,18)$ for $T=71$ and $(8,17)$ for $T=87$. The search uses the existence of a tiling fixed by all symmetries of the square. Each example can be reconstructed from a single integer of at most 20 bits and the side length.
\end{abstract}

\topic{1. The problem and the result}
In the second problem of his August 2011 \emph{Math Magic} column, Friedman asked for the smallest square jigsaw with a prescribed number of solutions. The comparison here is with his published table. It does not establish priority.

Let $B_n=\{0,\ldots,n-1\}^2$ be a board of unit cells. A piece is a nonempty edge-connected set of cells, possibly with holes. Two pieces have the same type if a translation, rotation or reflection takes one to the other. A puzzle is a multiset of types. A tiling is a partition of $B_n$ realizing the multiset. Copies of a type are interchangeable. A symmetry of the board contributes a different solution precisely when it changes the partition.

\textbf{Computational theorem.} For each odd $T$ in $[1,101]$, the lexicographically least pair $(n,k)$ of side and number of pieces of a puzzle with exactly $T$ tilings is the pair in Table 2. The one-piece puzzle is allowed.
\begin{center}
\begin{tabular}{@{}c@{\hspace{1.55cm}}c@{}}
\begin{tikzpicture}[x=0.566667cm,y=-0.566667cm,line cap=rect]
\fill[navy] (0,0) rectangle ++(1,1);
\fill[navy] (1,0) rectangle ++(1,1);
\fill[navy] (2,0) rectangle ++(1,1);
\fill[navy] (3,0) rectangle ++(1,1);
\fill[navy] (4,0) rectangle ++(1,1);
\fill[navy] (5,0) rectangle ++(1,1);
\fill[navy] (6,0) rectangle ++(1,1);
\fill[navy] (7,0) rectangle ++(1,1);
\fill[navy] (8,0) rectangle ++(1,1);
\fill[navy] (0,1) rectangle ++(1,1);
\fill[navy] (1,1) rectangle ++(1,1);
\fill[cream] (2,1) rectangle ++(1,1);
\fill[coral] (3,1) rectangle ++(1,1);
\fill[navy] (4,1) rectangle ++(1,1);
\fill[coral] (5,1) rectangle ++(1,1);
\fill[cream] (6,1) rectangle ++(1,1);
\fill[navy] (7,1) rectangle ++(1,1);
\fill[navy] (8,1) rectangle ++(1,1);
\fill[navy] (0,2) rectangle ++(1,1);
\fill[cream] (1,2) rectangle ++(1,1);
\fill[coral] (2,2) rectangle ++(1,1);
\fill[coral] (3,2) rectangle ++(1,1);
\fill[navy] (4,2) rectangle ++(1,1);
\fill[coral] (5,2) rectangle ++(1,1);
\fill[coral] (6,2) rectangle ++(1,1);
\fill[cream] (7,2) rectangle ++(1,1);
\fill[navy] (8,2) rectangle ++(1,1);
\fill[navy] (0,3) rectangle ++(1,1);
\fill[coral] (1,3) rectangle ++(1,1);
\fill[coral] (2,3) rectangle ++(1,1);
\fill[coral] (3,3) rectangle ++(1,1);
\fill[cream] (4,3) rectangle ++(1,1);
\fill[coral] (5,3) rectangle ++(1,1);
\fill[coral] (6,3) rectangle ++(1,1);
\fill[coral] (7,3) rectangle ++(1,1);
\fill[navy] (8,3) rectangle ++(1,1);
\fill[navy] (0,4) rectangle ++(1,1);
\fill[navy] (1,4) rectangle ++(1,1);
\fill[navy] (2,4) rectangle ++(1,1);
\fill[cream] (3,4) rectangle ++(1,1);
\fill[cream] (4,4) rectangle ++(1,1);
\fill[cream] (5,4) rectangle ++(1,1);
\fill[navy] (6,4) rectangle ++(1,1);
\fill[navy] (7,4) rectangle ++(1,1);
\fill[navy] (8,4) rectangle ++(1,1);
\fill[navy] (0,5) rectangle ++(1,1);
\fill[coral] (1,5) rectangle ++(1,1);
\fill[coral] (2,5) rectangle ++(1,1);
\fill[coral] (3,5) rectangle ++(1,1);
\fill[cream] (4,5) rectangle ++(1,1);
\fill[coral] (5,5) rectangle ++(1,1);
\fill[coral] (6,5) rectangle ++(1,1);
\fill[coral] (7,5) rectangle ++(1,1);
\fill[navy] (8,5) rectangle ++(1,1);
\fill[navy] (0,6) rectangle ++(1,1);
\fill[cream] (1,6) rectangle ++(1,1);
\fill[coral] (2,6) rectangle ++(1,1);
\fill[coral] (3,6) rectangle ++(1,1);
\fill[navy] (4,6) rectangle ++(1,1);
\fill[coral] (5,6) rectangle ++(1,1);
\fill[coral] (6,6) rectangle ++(1,1);
\fill[cream] (7,6) rectangle ++(1,1);
\fill[navy] (8,6) rectangle ++(1,1);
\fill[navy] (0,7) rectangle ++(1,1);
\fill[navy] (1,7) rectangle ++(1,1);
\fill[cream] (2,7) rectangle ++(1,1);
\fill[coral] (3,7) rectangle ++(1,1);
\fill[navy] (4,7) rectangle ++(1,1);
\fill[coral] (5,7) rectangle ++(1,1);
\fill[cream] (6,7) rectangle ++(1,1);
\fill[navy] (7,7) rectangle ++(1,1);
\fill[navy] (8,7) rectangle ++(1,1);
\fill[navy] (0,8) rectangle ++(1,1);
\fill[navy] (1,8) rectangle ++(1,1);
\fill[navy] (2,8) rectangle ++(1,1);
\fill[navy] (3,8) rectangle ++(1,1);
\fill[navy] (4,8) rectangle ++(1,1);
\fill[navy] (5,8) rectangle ++(1,1);
\fill[navy] (6,8) rectangle ++(1,1);
\fill[navy] (7,8) rectangle ++(1,1);
\fill[navy] (8,8) rectangle ++(1,1);
\draw[black!22,line width=.2pt] (1,0)--(1,9) (0,1)--(9,1);
\draw[black!22,line width=.2pt] (2,0)--(2,9) (0,2)--(9,2);
\draw[black!22,line width=.2pt] (3,0)--(3,9) (0,3)--(9,3);
\draw[black!22,line width=.2pt] (4,0)--(4,9) (0,4)--(9,4);
\draw[black!22,line width=.2pt] (5,0)--(5,9) (0,5)--(9,5);
\draw[black!22,line width=.2pt] (6,0)--(6,9) (0,6)--(9,6);
\draw[black!22,line width=.2pt] (7,0)--(7,9) (0,7)--(9,7);
\draw[black!22,line width=.2pt] (8,0)--(8,9) (0,8)--(9,8);
\draw[white,line width=1.25pt] (2,1) -- ++(1,0);
\draw[white,line width=1.25pt] (2,1) -- ++(0,1);
\draw[white,line width=1.25pt] (3,1) -- ++(1,0);
\draw[white,line width=1.25pt] (3,1) -- ++(0,1);
\draw[white,line width=1.25pt] (4,1) -- ++(0,1);
\draw[white,line width=1.25pt] (5,1) -- ++(1,0);
\draw[white,line width=1.25pt] (5,1) -- ++(0,1);
\draw[white,line width=1.25pt] (6,1) -- ++(1,0);
\draw[white,line width=1.25pt] (6,1) -- ++(0,1);
\draw[white,line width=1.25pt] (7,1) -- ++(0,1);
\draw[white,line width=1.25pt] (1,2) -- ++(1,0);
\draw[white,line width=1.25pt] (1,2) -- ++(0,1);
\draw[white,line width=1.25pt] (2,2) -- ++(1,0);
\draw[white,line width=1.25pt] (2,2) -- ++(0,1);
\draw[white,line width=1.25pt] (4,2) -- ++(0,1);
\draw[white,line width=1.25pt] (5,2) -- ++(0,1);
\draw[white,line width=1.25pt] (6,2) -- ++(1,0);
\draw[white,line width=1.25pt] (7,2) -- ++(1,0);
\draw[white,line width=1.25pt] (7,2) -- ++(0,1);
\draw[white,line width=1.25pt] (8,2) -- ++(0,1);
\draw[white,line width=1.25pt] (1,3) -- ++(1,0);
\draw[white,line width=1.25pt] (1,3) -- ++(0,1);
\draw[white,line width=1.25pt] (4,3) -- ++(1,0);
\draw[white,line width=1.25pt] (4,3) -- ++(0,1);
\draw[white,line width=1.25pt] (5,3) -- ++(0,1);
\draw[white,line width=1.25pt] (7,3) -- ++(1,0);
\draw[white,line width=1.25pt] (8,3) -- ++(0,1);
\draw[white,line width=1.25pt] (1,4) -- ++(1,0);
\draw[white,line width=1.25pt] (2,4) -- ++(1,0);
\draw[white,line width=1.25pt] (3,4) -- ++(1,0);
\draw[white,line width=1.25pt] (3,4) -- ++(0,1);
\draw[white,line width=1.25pt] (4,4) -- ++(1,0);
\draw[white,line width=1.25pt] (4,4) -- ++(0,1);
\draw[white,line width=1.25pt] (5,4) -- ++(1,0);
\draw[white,line width=1.25pt] (5,4) -- ++(0,1);
\draw[white,line width=1.25pt] (6,4) -- ++(1,0);
\draw[white,line width=1.25pt] (6,4) -- ++(0,1);
\draw[white,line width=1.25pt] (7,4) -- ++(1,0);
\draw[white,line width=1.25pt] (1,5) -- ++(1,0);
\draw[white,line width=1.25pt] (1,5) -- ++(0,1);
\draw[white,line width=1.25pt] (2,5) -- ++(1,0);
\draw[white,line width=1.25pt] (3,5) -- ++(1,0);
\draw[white,line width=1.25pt] (4,5) -- ++(1,0);
\draw[white,line width=1.25pt] (4,5) -- ++(0,1);
\draw[white,line width=1.25pt] (5,5) -- ++(1,0);
\draw[white,line width=1.25pt] (5,5) -- ++(0,1);
\draw[white,line width=1.25pt] (6,5) -- ++(1,0);
\draw[white,line width=1.25pt] (7,5) -- ++(1,0);
\draw[white,line width=1.25pt] (8,5) -- ++(0,1);
\draw[white,line width=1.25pt] (1,6) -- ++(1,0);
\draw[white,line width=1.25pt] (1,6) -- ++(0,1);
\draw[white,line width=1.25pt] (2,6) -- ++(0,1);
\draw[white,line width=1.25pt] (4,6) -- ++(1,0);
\draw[white,line width=1.25pt] (4,6) -- ++(0,1);
\draw[white,line width=1.25pt] (5,6) -- ++(0,1);
\draw[white,line width=1.25pt] (7,6) -- ++(1,0);
\draw[white,line width=1.25pt] (7,6) -- ++(0,1);
\draw[white,line width=1.25pt] (8,6) -- ++(0,1);
\draw[white,line width=1.25pt] (1,7) -- ++(1,0);
\draw[white,line width=1.25pt] (2,7) -- ++(1,0);
\draw[white,line width=1.25pt] (2,7) -- ++(0,1);
\draw[white,line width=1.25pt] (3,7) -- ++(0,1);
\draw[white,line width=1.25pt] (4,7) -- ++(0,1);
\draw[white,line width=1.25pt] (5,7) -- ++(0,1);
\draw[white,line width=1.25pt] (6,7) -- ++(1,0);
\draw[white,line width=1.25pt] (6,7) -- ++(0,1);
\draw[white,line width=1.25pt] (7,7) -- ++(1,0);
\draw[white,line width=1.25pt] (7,7) -- ++(0,1);
\draw[white,line width=1.25pt] (2,8) -- ++(1,0);
\draw[white,line width=1.25pt] (3,8) -- ++(1,0);
\draw[white,line width=1.25pt] (5,8) -- ++(1,0);
\draw[white,line width=1.25pt] (6,8) -- ++(1,0);
\draw[navy,line width=.55pt] (0,0) rectangle (9,9);\end{tikzpicture} & \begin{tikzpicture}[x=0.637500cm,y=-0.637500cm,line cap=rect]
\fill[jade] (0,0) rectangle ++(1,1);
\fill[jade] (1,0) rectangle ++(1,1);
\fill[gold] (2,0) rectangle ++(1,1);
\fill[gold] (3,0) rectangle ++(1,1);
\fill[gold] (4,0) rectangle ++(1,1);
\fill[gold] (5,0) rectangle ++(1,1);
\fill[jade] (6,0) rectangle ++(1,1);
\fill[jade] (7,0) rectangle ++(1,1);
\fill[jade] (0,1) rectangle ++(1,1);
\fill[jade] (1,1) rectangle ++(1,1);
\fill[jade] (2,1) rectangle ++(1,1);
\fill[gold] (3,1) rectangle ++(1,1);
\fill[gold] (4,1) rectangle ++(1,1);
\fill[jade] (5,1) rectangle ++(1,1);
\fill[jade] (6,1) rectangle ++(1,1);
\fill[jade] (7,1) rectangle ++(1,1);
\fill[gold] (0,2) rectangle ++(1,1);
\fill[jade] (1,2) rectangle ++(1,1);
\fill[jade] (2,2) rectangle ++(1,1);
\fill[navy] (3,2) rectangle ++(1,1);
\fill[navy] (4,2) rectangle ++(1,1);
\fill[jade] (5,2) rectangle ++(1,1);
\fill[jade] (6,2) rectangle ++(1,1);
\fill[gold] (7,2) rectangle ++(1,1);
\fill[gold] (0,3) rectangle ++(1,1);
\fill[gold] (1,3) rectangle ++(1,1);
\fill[navy] (2,3) rectangle ++(1,1);
\fill[navy] (3,3) rectangle ++(1,1);
\fill[navy] (4,3) rectangle ++(1,1);
\fill[navy] (5,3) rectangle ++(1,1);
\fill[gold] (6,3) rectangle ++(1,1);
\fill[gold] (7,3) rectangle ++(1,1);
\fill[gold] (0,4) rectangle ++(1,1);
\fill[gold] (1,4) rectangle ++(1,1);
\fill[navy] (2,4) rectangle ++(1,1);
\fill[navy] (3,4) rectangle ++(1,1);
\fill[navy] (4,4) rectangle ++(1,1);
\fill[navy] (5,4) rectangle ++(1,1);
\fill[gold] (6,4) rectangle ++(1,1);
\fill[gold] (7,4) rectangle ++(1,1);
\fill[gold] (0,5) rectangle ++(1,1);
\fill[jade] (1,5) rectangle ++(1,1);
\fill[jade] (2,5) rectangle ++(1,1);
\fill[navy] (3,5) rectangle ++(1,1);
\fill[navy] (4,5) rectangle ++(1,1);
\fill[jade] (5,5) rectangle ++(1,1);
\fill[jade] (6,5) rectangle ++(1,1);
\fill[gold] (7,5) rectangle ++(1,1);
\fill[jade] (0,6) rectangle ++(1,1);
\fill[jade] (1,6) rectangle ++(1,1);
\fill[jade] (2,6) rectangle ++(1,1);
\fill[gold] (3,6) rectangle ++(1,1);
\fill[gold] (4,6) rectangle ++(1,1);
\fill[jade] (5,6) rectangle ++(1,1);
\fill[jade] (6,6) rectangle ++(1,1);
\fill[jade] (7,6) rectangle ++(1,1);
\fill[jade] (0,7) rectangle ++(1,1);
\fill[jade] (1,7) rectangle ++(1,1);
\fill[gold] (2,7) rectangle ++(1,1);
\fill[gold] (3,7) rectangle ++(1,1);
\fill[gold] (4,7) rectangle ++(1,1);
\fill[gold] (5,7) rectangle ++(1,1);
\fill[jade] (6,7) rectangle ++(1,1);
\fill[jade] (7,7) rectangle ++(1,1);
\draw[black!22,line width=.2pt] (1,0)--(1,8) (0,1)--(8,1);
\draw[black!22,line width=.2pt] (2,0)--(2,8) (0,2)--(8,2);
\draw[black!22,line width=.2pt] (3,0)--(3,8) (0,3)--(8,3);
\draw[black!22,line width=.2pt] (4,0)--(4,8) (0,4)--(8,4);
\draw[black!22,line width=.2pt] (5,0)--(5,8) (0,5)--(8,5);
\draw[black!22,line width=.2pt] (6,0)--(6,8) (0,6)--(8,6);
\draw[black!22,line width=.2pt] (7,0)--(7,8) (0,7)--(8,7);
\draw[white,line width=1.25pt] (2,0) -- ++(0,1);
\draw[white,line width=1.25pt] (4,0) -- ++(0,1);
\draw[white,line width=1.25pt] (6,0) -- ++(0,1);
\draw[white,line width=1.25pt] (2,1) -- ++(1,0);
\draw[white,line width=1.25pt] (3,1) -- ++(1,0);
\draw[white,line width=1.25pt] (3,1) -- ++(0,1);
\draw[white,line width=1.25pt] (4,1) -- ++(1,0);
\draw[white,line width=1.25pt] (5,1) -- ++(1,0);
\draw[white,line width=1.25pt] (5,1) -- ++(0,1);
\draw[white,line width=1.25pt] (0,2) -- ++(1,0);
\draw[white,line width=1.25pt] (1,2) -- ++(0,1);
\draw[white,line width=1.25pt] (3,2) -- ++(1,0);
\draw[white,line width=1.25pt] (3,2) -- ++(0,1);
\draw[white,line width=1.25pt] (4,2) -- ++(1,0);
\draw[white,line width=1.25pt] (5,2) -- ++(0,1);
\draw[white,line width=1.25pt] (7,2) -- ++(1,0);
\draw[white,line width=1.25pt] (7,2) -- ++(0,1);
\draw[white,line width=1.25pt] (1,3) -- ++(1,0);
\draw[white,line width=1.25pt] (1,3) -- ++(0,1);
\draw[white,line width=1.25pt] (2,3) -- ++(1,0);
\draw[white,line width=1.25pt] (2,3) -- ++(0,1);
\draw[white,line width=1.25pt] (5,3) -- ++(1,0);
\draw[white,line width=1.25pt] (6,3) -- ++(1,0);
\draw[white,line width=1.25pt] (6,3) -- ++(0,1);
\draw[white,line width=1.25pt] (7,3) -- ++(0,1);
\draw[white,line width=1.25pt] (0,4) -- ++(1,0);
\draw[white,line width=1.25pt] (1,4) -- ++(0,1);
\draw[white,line width=1.25pt] (2,4) -- ++(0,1);
\draw[white,line width=1.25pt] (6,4) -- ++(0,1);
\draw[white,line width=1.25pt] (7,4) -- ++(1,0);
\draw[white,line width=1.25pt] (7,4) -- ++(0,1);
\draw[white,line width=1.25pt] (1,5) -- ++(1,0);
\draw[white,line width=1.25pt] (1,5) -- ++(0,1);
\draw[white,line width=1.25pt] (2,5) -- ++(1,0);
\draw[white,line width=1.25pt] (3,5) -- ++(0,1);
\draw[white,line width=1.25pt] (5,5) -- ++(1,0);
\draw[white,line width=1.25pt] (5,5) -- ++(0,1);
\draw[white,line width=1.25pt] (6,5) -- ++(1,0);
\draw[white,line width=1.25pt] (7,5) -- ++(0,1);
\draw[white,line width=1.25pt] (0,6) -- ++(1,0);
\draw[white,line width=1.25pt] (3,6) -- ++(1,0);
\draw[white,line width=1.25pt] (3,6) -- ++(0,1);
\draw[white,line width=1.25pt] (4,6) -- ++(1,0);
\draw[white,line width=1.25pt] (5,6) -- ++(0,1);
\draw[white,line width=1.25pt] (7,6) -- ++(1,0);
\draw[white,line width=1.25pt] (2,7) -- ++(1,0);
\draw[white,line width=1.25pt] (2,7) -- ++(0,1);
\draw[white,line width=1.25pt] (3,7) -- ++(1,0);
\draw[white,line width=1.25pt] (4,7) -- ++(1,0);
\draw[white,line width=1.25pt] (4,7) -- ++(0,1);
\draw[white,line width=1.25pt] (5,7) -- ++(1,0);
\draw[white,line width=1.25pt] (6,7) -- ++(0,1);
\draw[navy,line width=.55pt] (0,0) rectangle (8,8);\end{tikzpicture}\\[3pt]
\textbf{71 solutions} & \textbf{87 solutions}\\
$9\times9$, 18 pieces & $8\times8$, 17 pieces
\end{tabular}
\end{center}

\textbf{Figure 1.} The thick white seams give partitions for two entries. Friedman's table lists sides 23 and 20, respectively. The left puzzle uses a frame of area 44, four staircases of area 6 and thirteen single cells. The right uses a cross of area 12, four pieces of area 7 and twelve dominoes. In both, the multiset of shapes is determined by the depicted partition.

\newpage
\topic{2. A complete candidate set}
\textbf{Lemma.} A puzzle with an odd number of tilings of $B_n$ admits a tiling fixed by all of $D_4$, the group of eight symmetries of the square.

\emph{Proof.} Every group element preserves each piece type and therefore acts on the set of tilings. By orbit--stabilizer each orbit has size 1, 2, 4 or 8. The parity of the total is the parity of the number of size-one orbits. A fixed partition may permute copies of a type under a symmetry. \hfill\rule{5pt}{5pt}

Regard cells as vertices, with edges between side neighbors. In a fixed tiling, mark every edge whose endpoints share a piece. Marked edges form a union of orbits. Their connected components recover precisely the pieces by edge connectivity. Conversely any union of edge orbits gives a fixed partition by taking components. Extra edges internal to a component can produce duplicates. Retaining one copy of each multiset of shapes eliminates these without changing its tiling count.

\textbf{Encoding.} Number rows and columns from zero. For the edge from $(r,c)$ to $(r,c+1)$ use bit
\[
 j=\lfloor n/2\rfloor\min(r,n-1-r)+\min(c,n-2-c).
\]
For a vertical edge, transpose its endpoints first. Read bit zero as the least significant bit of the decimal integer $M$. Join the cells across every edge whose bit is one. Each connected component, including an isolated cell, is one piece.

Indeed, transposition takes vertical edges to horizontal edges, and the symmetries preserving the horizontal direction reverse rows and columns independently. The two minima thus classify edge orbits, giving $d=\lceil n/2\rceil\lfloor n/2\rfloor$ orbits and $2^d$ candidate masks. For $n=1$ the edge set is empty.

\topic{3. Counting all tilings of a candidate}
Give a type a canonical representative by translating each of its eight images so that its minimum row and minimum column are zero, then taking the lexicographically least sorted cell list. The sorted list of representatives, with repetition, is a complete key for a multiset. For each type $a$, form the set $\mathcal P_a$ of distinct placements obtained by fitting each image into $B_n$ at every integral translation.

Let $U$ be the free cells and $m$ the vector of remaining multiplicities. Set $F(\emptyset,0)=1$. On reachable nonempty states let $u$ be the first cell of $U$ in row order and compute
\[
 F(U,m)=\min\left(102,\quad
 \sum_{a:m_a>0}\;\sum_{\substack{P\in\mathcal P_a\\u\in P,\ P\subseteq U}}
 F(U\setminus P,m-e_a)\right).
\]
Each tiling has exactly one piece covering $u$, and the resulting branches are disjoint and exhaustive. Induction on $|U|$ proves that this is the tiling count capped at 102, since all summands are nonnegative. No multiplicity factor occurs. One may first place a type occurring once by summing over its distinct placements instead. Exact cached states include both $U$ and $m$.

\newpage
\topic{4. Finite bounds and replication}
Decode each entry of Table 2, check the component count $k$, and evaluate $F$ on the resulting multiset to verify $T$. These upper bounds give $n\leq9$ for all targets and $k\leq18$ whenever the displayed side is 9. Thus any improvement must occur on sides 1 through 8 or on side 9 with at most 17 pieces.

For each side, traverse every mask from 0 through $2^d-1$, form the components and deduplicate by multiset. For each retained candidate within the stated bounds, evaluate $F$ on the whole board. Whenever the count is an odd $T\leq101$, compare its pair with that target's entry. No smaller pair occurred. By the lemma this search includes every possible improvement, completing the computational proof.
\begin{center}
\small
\textbf{Table 1.} Candidate counts by side. The final row applies the piece bound.\\[5pt]
\begin{tabular}{rrrrr}
\toprule
$n$ & $d$ & Masks & Distinct multisets & Multisets counted\\
\midrule
1&0&1&1&1\\
2&1&2&2&2\\
3&2&4&4&4\\
4&4&16&11&11\\
5&6&64&44&44\\
6&9&512&159&159\\
7&12&4,096&1,310&1,310\\
8&16&65,536&6,013&6,013\\
9&20&1,048,576&103,953&20,028\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Cross-checks.} Two implementations agreed on all 51 minima. One explicitly transformed edges by the eight symmetries and joined their endpoints with a disjoint-set structure. The other used the folded coordinates of Section 2 and flood fill. The latter enumerated 27,572 candidate multisets within the comparison bounds, in addition to checking the supplied examples. Both searches rely on the same lemma and counting conventions.

An uncapped enumeration grouped all solutions of Figure 1 into orbits. In order of orbit sizes $1,2,4,8$, the numbers of orbits were $(1,1,3,7)$ for 71 and $(1,3,4,8)$ for 87. Thus $1+2+12+56=71$ and $1+6+16+64=87$.

\textbf{Hole-free variant.} The mask $M=669876$ on side 9 gives 25 hole-free pieces and 71 tilings with orbit counts $(1,1,7,5)$. Thus forbidding holes preserves the least side for this target. The minimum of 18 pieces in Table 2 refers to the model allowing holes.

\newpage
\topic{5. Constructions and minima}
\textbf{Table 2.} Each group of four columns gives the target $T$, least side $n$, least piece count $k$ at that side, and the decimal mask $M$ of one tiling. Section 2 gives the decoding rule. As a check, $(n,M)=(4,8)$ joins only the four edges of the central $2\times2$ block. Its position can be chosen in nine ways and the remaining twelve cells are singletons.
\begin{center}
\setlength{\tabcolsep}{4.9pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrr@{\hspace{1.5em}}rrrr@{\hspace{1.5em}}rrrr@{}}
\toprule
$T$ & $n$ & $k$ & $M$ & $T$ & $n$ & $k$ & $M$ & $T$ & $n$ & $k$ & $M$\\
\midrule
\textbf{1} & 1 & 1 & 0 & \textbf{35} & 9 & 13 & 767829 & \textbf{69} & 7 & 14 & 61\\
\textbf{3} & 6 & 5 & 143 & \textbf{37} & 8 & 13 & 61131 & \textbf{71} & 9 & 18 & 222239\\
\textbf{5} & 4 & 5 & 9 & \textbf{39} & 9 & 13 & 908491 & \textbf{73} & 7 & 10 & 1071\\
\textbf{7} & 6 & 20 & 24 & \textbf{41} & 8 & 13 & 56373 & \textbf{75} & 9 & 17 & 869269\\
\textbf{9} & 4 & 13 & 8 & \textbf{43} & 8 & 20 & 14524 & \textbf{77} & 8 & 13 & 11997\\
\textbf{11} & 7 & 17 & 2588 & \textbf{45} & 6 & 13 & 425 & \textbf{79} & 5 & 13 & 5\\
\textbf{13} & 7 & 13 & 3498 & \textbf{47} & 8 & 12 & 17623 & \textbf{81} & 7 & 13 & 2969\\
\textbf{15} & 8 & 13 & 11165 & \textbf{49} & 8 & 9 & 39799 & \textbf{83} & 8 & 13 & 35707\\
\textbf{17} & 6 & 9 & 275 & \textbf{51} & 7 & 17 & 1564 & \textbf{85} & 7 & 13 & 2906\\
\textbf{19} & 8 & 13 & 43447 & \textbf{53} & 8 & 17 & 34365 & \textbf{87} & 8 & 17 & 51893\\
\textbf{21} & 7 & 10 & 2095 & \textbf{55} & 8 & 13 & 42613 & \textbf{89} & 8 & 13 & 25631\\
\textbf{23} & 7 & 13 & 2205 & \textbf{57} & 9 & 14 & 222509 & \textbf{91} & 8 & 13 & 11181\\
\textbf{25} & 6 & 33 & 256 & \textbf{59} & 8 & 13 & 47790 & \textbf{93} & 8 & 12 & 18071\\
\textbf{27} & 6 & 12 & 109 & \textbf{61} & 8 & 11 & 35935 & \textbf{95} & 8 & 13 & 42023\\
\textbf{29} & 6 & 9 & 61 & \textbf{63} & 9 & 17 & 735709 & \textbf{97} & 8 & 13 & 7733\\
\textbf{31} & 8 & 17 & 51511 & \textbf{65} & 6 & 22 & 304 & \textbf{99} & 9 & 17 & 408499\\
\textbf{33} & 8 & 12 & 9853 & \textbf{67} & 7 & 13 & 1686 & \textbf{101} & 8 & 9 & 16991\\
\bottomrule
\end{tabular}
\end{center}

\textbf{Scope.} A puzzle with an even count can lack a fully symmetric tiling. For example, two dominoes tile a $2\times2$ tray in two ways, which a quarter turn exchanges. The search therefore gives no general minimum for even targets. The computation also makes no assertion about odd targets larger than 101.

\reference

\credit
\end{document}